\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lcm}{\operatorname{lcm}}

\title[Prime factors of shifted factorials]{Least prime factors of $n!+1$ and largest prime factors of $n!+f(n)$ for non-polynomial $f$}
\author{V\'ictor G\'omez Est\'evez}
\address{Independent researcher}
\email{victor@machbel.com}
\date{}

\begin{document}
\begin{abstract}
Let $p(m)$ and $P(m)$ denote the least and the largest prime factor of $m$.
We prove that for every $C>2$ there are infinitely many odd $m$ with
\[
m<p(m!+1)<m\Bigl(1+\frac{C}{\log m}\Bigr).
\]
In particular $\liminf_{m\ \mathrm{odd}}p(m!+1)/m=1$. Stewart proved this $\liminf$ is at most
$(\sqrt{145}-1)/8\approx1.380$. We also obtain the analogue for $p(m!-1)$ with $m$ even, and, for every $C>1$, infinitely many $m$ with $p((m!)^2+1)<m(1+C/\log m)$. We also show that,
for every integer sequence $f$ with $f(n)\neq0$, $|f(n)|\le e^{O(n)}$ and $|f(n+1)|\ll|f(n)|$,
and for every $0<c<1$, the inequality $P(n!+f(n))>cn\log n$ holds on a set of lower density at least $1-c$.
The same holds for $(n!)^\nu+f(n)$, for every fixed integer $\nu\ge1$. For example it holds for $f(n)=2^n-1$, where Luca and Shparlinski proved $\limsup P(n!+2^n-1)/n\ge(2\pi^2+3)/18\approx1.263$.
All these results rest on a recent theorem of convariance on distinct prime divisors of $n!+f(n)$ for polynomial $f$.
That theorem has not yet been refereed, so we give a complete, self-contained proof of it, in the generality needed here. Finally, we make it effective: the number of exceptional $n\le N$ is $O(N(\log\log N)^{-1/9})$.
\end{abstract}
\maketitle

\section{Introduction}

For an integer $m>1$ let $p(m)$ and $P(m)$ be its least and its largest prime factor.

\subsection*{Least prime factors}
Every prime factor of $m!+1$ exceeds $m$. When $m+1$ is prime, Wilson's theorem gives $p(m!+1)=m+1$, so the interesting case is $m+1$ composite, in particular every odd $m\ge3$.
Erd\H{o}s and Stewart~\cite{ES76} proved that
\[
p(m!+1)>m+(1-o(1))\log m\log\log m
\]
when $m+1$ is composite, and they indicated that $p(m!+1)<2m$ for infinitely many such $m$. Stewart~\cite[Theorem 1]{Ste04} proved that
$p(m!+1)<(\frac{\sqrt{145}-1}{8}+\varepsilon)m$ for infinitely many odd $m$. Lai~\cite{Lai} remarks, without giving details, that his method lowers this constant to
$\frac14(\sqrt{81\log^22+16}-9\log2+4)\approx1.293$.

\begin{theorem}\label{thm:least}
Let $C>2$. There are infinitely many odd integers $m$ with
\[
m<p(m!+1)<m\Bigl(1+\frac{C}{\log m}\Bigr),
\]
and infinitely many even integers $m$ with
\[
m<p(m!-1)<m\Bigl(1+\frac{C}{\log m}\Bigr).
\]
Consequently $\liminf_{m\ \mathrm{odd}}p(m!+1)/m=\liminf_{m\ \mathrm{even}}p(m!-1)/m=1$.
\end{theorem}

For $m!-1$ the trivial case is $m+2$ prime, where Wilson's theorem gives $m+2\mid m!-1$. For even $m\ge4$ this cannot happen, and in fact $p(m!-1)\ge m+3$, since $m!\equiv-1\not\equiv1\pmod{m+1}$ when $m+1$ is prime.

Theorem~\ref{thm:least} combines Wilson's reflection
$n!\,(Q-1-n)!\equiv(-1)^{n+1}\pmod Q$, used in~\cite{ES76,Ste04}, with the existence of many $n$ of a given parity for which $n!+1$ has a prime factor of size $\gg n\log n$.

\subsection*{Largest prime factors}
For nonzero $f\in\mathbb Z[X]$, Luca and Shparlinski~\cite{LS05a} proved that $\limsup P(n!+f(n))/n\ge5/2$. Stewart~\cite{Ste04} proved $\limsup P(n!+1)/n\ge 11/2$, and Lai~\cite{Lai} proved $1+9\log2$ for all such $f$.
Very recently convariance~\cite{Conv} proved a much stronger statement, by an argument of a different nature.

\begin{theorem}[convariance]\label{thm:conv}
Let $f\in\mathbb Z[X]\setminus\{0\}$. Then all but $o(N)$ of the integers $n\le N$ can be assigned pairwise distinct primes $p_n>N$ with $p_n\mid n!+f(n)$.
\end{theorem}

Since there are only $(c+o(1))N$ primes up to $cN\log N$, this implies that $P(n!+f(n))>cn\log n$ on a set of lower density at least $1-c$, for every $0<c<1$.
The case $f=1$ was previously known only under the $abc$ conjecture: Murty and Wong~\cite{MW02} showed that $abc$ implies $P(n!+1)\ge(1-o(1))n\log n$ for all $n$, and Lai~\cite{Lai2} has recently presented a short argument, found by an AI model, showing that $abc$ implies $\limsup P(n!+1)/(n^{3/2}\log n)\ge 2\sqrt2/3$. Proofs of the $abc$ conjecture were announced in December 2026~\cite{OAI,AL}. If they are confirmed, the statements about $P(n!+1)$ in this note will be superseded by these conditional results. Our results are unconditional, and the statements about the \emph{least} prime factor (Theorem~\ref{thm:least} and Corollary~\ref{cor:square}) do not seem to follow from $abc$ in this way. Erd\H{o}s's question whether $P(n!+1)/n\to\infty$~\cite[Problem \#977]{Bloom} is open unconditionally.

Luca and Shparlinski~\cite{LS05b} also studied $P(n!+2^n-1)$. They showed that its $\limsup$ divided by $n$ is at least $(2\pi^2+3)/18\approx1.263$, and Lai~\cite{Lai} remarks that his method gives $1+\frac{2\pi^2-15}{6}\log\frac32\approx1.320$.
The polynomial hypothesis in~\cite{Conv} is used only through a few growth properties of $f$. We isolate them as follows.

\medskip
\noindent\textbf{Hypothesis (F).} $f\colon\mathbb Z_{\ge1}\to\mathbb Z$, and there are constants $C_f\ge1$ and $n_f$ such that for all $n\ge n_f$:
\[
f(n)\neq0,\qquad |f(n)|\le e^{C_fn},\qquad |f(n+1)|\le C_f|f(n)| .
\]

Every nonzero polynomial satisfies (F). So do $2^n-1$, $a^n+b$ with $|a|\ge2$, and the Fibonacci numbers.

\begin{theorem}\label{thm:main}
Let $f$ satisfy \textup{(F)} and put $M_n=n!+f(n)$. Then all but $o(N)$ of the integers $n\le N$ can be assigned pairwise distinct primes $p_n>N$ with $p_n\mid M_n$. Consequently:
\begin{enumerate}
\item for every $0<c<1$, the set of $n$ with $P(M_n)>cn\log n$ has lower density at least $1-c$;
\item for every $A>0$, $\#\{n\le N: P(M_n)\le An\}=o(N)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:2n}
$P(n!+2^n-1)>cn\log n$ on a set of $n$ of lower density at least $1-c$, for every $0<c<1$. Moreover, for every $A>0$ the inequality $P(n!+2^n-1)>An$ holds on a set of density one.
\end{corollary}

Theorem~\ref{thm:main} is due to convariance~\cite{Conv} when $f$ is a polynomial. Sections~\ref{sec:phase}--\ref{sec:count} give a complete proof under (F). The argument is the one of~\cite{Conv}. We write it out in full for two reasons: \cite{Conv} has not been refereed, and Theorem~\ref{thm:least} depends on it.

\subsection*{Powers of factorials}
In Section~\ref{sec:powers} we extend Theorem~\ref{thm:main} to $(n!)^\nu+f(n)$ for fixed $\nu\ge1$. For $(m!)^2+1$ the Wilson argument works for both parities, and we obtain, for every $C>1$, infinitely many $m$ with $p((m!)^2+1)<m(1+C/\log m)$ (Corollary~\ref{cor:square}).

\subsection*{An effective rate}
The proof in~\cite{Conv} uses Kronecker's theorem and gives no rate in the $o(N)$. In Section~\ref{sec:effective} we replace it by a quantitative form and show that the number of exceptional $n\le N$ in Theorem~\ref{thm:main} is $O(N(\log\log N)^{-1/9})$. In particular $P(n!+f(n))>n\log n\,(\log\log n)^{-1/9}$ for all $n\le N$ outside a set of size $O(N(\log\log N)^{-1/9})$ (Theorem~\ref{thm:effective}).

\section{A phase and an interval of levels}\label{sec:phase}

Fix $f$ satisfying (F). Fix $0<\varepsilon<1/10$ and an integer $K\ge1$. Let $q$ be the least prime with $q>\max\{10/\varepsilon,\,2K+3\}$, and put
\[
H=\lceil 3q/\varepsilon\rceil .
\]
Then $q<H<q^2$. All constants below depend only on $f,\varepsilon,K$. Let $N$ be large, and put
\[
L=\log N,\qquad w=N/\sqrt L .
\]
Here $\{y\}$ denotes the fractional part.

\begin{lemma}\label{lem:phase}
There are $\tau>0$ and $0<\lambda<\varepsilon/4$ such that
\[
2\lambda<\{\tau\log(q/k)\}<\varepsilon/2\qquad(1\le k\le H,\ k\neq q).
\]
\end{lemma}

\begin{proof}
Put $\delta=\varepsilon/(20\log(2H))$. For primes $\ell\le H$ let $\theta_\ell=-\delta\log\ell$ if $\ell\neq q$, and $\theta_q=-\delta\log q+\varepsilon/4$. For $1\le k\le H$ put $\theta(k)=\sum_\ell v_\ell(k)\theta_\ell$.

Let $k\ne q$. If $q\nmid k$, then $\theta(q)-\theta(k)=\varepsilon/4-\delta\log(q/k)\in[\varepsilon/5,3\varepsilon/10]$. If $q\mid k$, then $k=qj$ with $2\le j<q$, because $k\le H<q^2$. In that case $\theta(q)-\theta(k)=\delta\log j\in[\delta\log2,\varepsilon/20]$. Hence all differences lie in $[\delta\log2,3\varepsilon/10]$.

The numbers $\log\ell$, $\ell\le H$ prime, are linearly independent over $\mathbb Q$. By Kronecker's theorem there is $\tau>0$ with $\|\tau\log\ell-\theta_\ell\|<\eta$ for all $\ell\le H$, where $\|\cdot\|$ is the distance to $\mathbb Z$ and $\eta(1+2\log_2H)<\frac12\delta\log2$. Then $\tau\log(q/k)\equiv\theta(q)-\theta(k)+\xi$ with $|\xi|<\frac12\delta\log 2$. Since $\theta(q)-\theta(k)+\xi\in(\frac12\delta\log2,\frac{3\varepsilon}{10}+\frac{\varepsilon}{20})\subset(0,1)$, this number is the fractional part. Take $\lambda=\frac14\delta\log2$.
\end{proof}

A \emph{level} of a set $A$ of integers is a number $kn$ with $n\in A$ and $k\ge1$ an integer.

\begin{lemma}\label{lem:levels}
For $N$ large there is a set $U\subset[\max\{n_f,\varepsilon N\},N]$ of integers such that
\[
|[1,N]\cap\mathbb Z\setminus U|\le 2\varepsilon N+O(N/\sqrt L),
\]
with the following property. For every nonempty $A\subseteq U$ there are reals $0\le a<b\le N$ with $A\cap(a,b)\neq\emptyset$ such that
\begin{enumerate}
\item every level $kn$ of $A$ with $qa-qw\le kn\le qb+qw$ has $k=q$;
\item no level of $A$ lies within distance $qw$ of $qa$ or of $qb$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $\tau,\lambda$ from Lemma~\ref{lem:phase}. Put $c_0=\min\{\varepsilon/20,\lambda q\varepsilon/(4\tau)\}$, and let $J$ be an integer with $J>3q/c_0$.

Let $n,m\in[\varepsilon N,N]$ and $k\ge1$ with $|kn-qm|\le c_0N$. Then $kn\le (q+c_0)N$, so $k\le (q+c_0)/\varepsilon\le H$. Also $|kn/(qm)-1|\le c_0/(q\varepsilon)<\frac12$, hence
\[
|\tau\log(kn/(qm))|\le 2\tau c_0/(q\varepsilon)\le\lambda .
\]

For $\beta\in[0,1)$ put $\phi(n)=\{\tau\log(n/N)+\beta\}$. Each $n$ has $\phi(n)>1-\varepsilon$ for a set of $\beta$ of measure $\varepsilon$. Hence some $\beta$ gives at most $\varepsilon N$ integers $n\le N$ with $\phi(n)>1-\varepsilon$; fix it. Let $U$ consist of the integers $n\in[\max\{n_f,\varepsilon N\},N]$ with $\phi(n)\le1-\varepsilon$ and $\operatorname{dist}(n,G)>w$, where $G=\{jN/J:0\le j\le J\}$. The excluded integers number at most $\varepsilon N+n_f+\varepsilon N+(J+1)(2w+1)$.

Let $A\subseteq U$ be nonempty, and let $m\in A$ maximise $\phi$ on $A$. Suppose $n\in A$, $k\ne q$ and $|kn-qm|\le c_0N$. Since
\[
\tau\log\frac nN=\tau\log\frac mN+\tau\log\frac qk+\tau\log\frac{kn}{qm},
\]
we have $\phi(n)\equiv\phi(m)+h\pmod1$ with $h=\{\tau\log(q/k)\}+\tau\log\frac{kn}{qm}\in(\lambda,\frac\varepsilon2+\lambda)\subset(0,\varepsilon)$. As $\phi(m)\le1-\varepsilon$, this gives $\phi(n)=\phi(m)+h>\phi(m)$, a contradiction. So every level of $A$ within $c_0N$ of $qm$ has $k=q$.

Since $m\in U$, $m$ is not within $w$ of $G$. Let $a<m<b$ be the consecutive points of $G$ around $m$. Since $qw=o(N)$, every number in $[qa-qw,qb+qw]$ is within $qN/J+qw<c_0N$ of $qm$, which proves (1). If a level $kn$ of $A$ were within $qw$ of $qa$ or $qb$, then $k=q$ by (1), so $n$ would be within $w$ of $G$. This is impossible for $n\in U$, which proves (2). If $a=0$, no level lies near $qa=0$ at all, since every level is at least $\varepsilon N>qw$.
\end{proof}

\section{Multiplicative relations among $1+f(n)/n!$}\label{sec:rel}

For $n\ge n_f$ put
\[
x_n=\frac{f(n)}{n!},\qquad R_n=1+x_n=\frac{M_n}{n!} .
\]
Enlarging $n_f$, we may assume $|x_n|\le\frac12$ for $n\ge n_f$. In particular $R_n>0$ and $M_n>1$. For $n\ge\varepsilon N$,
\begin{equation}\label{eq:xn}
\log|x_n|\le C_fn-n\log n+n\le -n(L-B),\qquad B:=C_f+1+\log(1/\varepsilon),
\end{equation}
and, for $n\ge\max\{n_f,\varepsilon N\}$ and $N$ large,
\begin{equation}\label{eq:ratio}
\Bigl|\frac{x_{n+1}}{x_n}\Bigr|=\frac{|f(n+1)|}{(n+1)|f(n)|}\le\frac{C_f}{\varepsilon N}<N^{-1/2}.
\end{equation}

\begin{lemma}\label{lem:gap}
Let $N$ be large, $A\subseteq[\max\{n_f,\varepsilon N\},N]$, and $e_n\in\mathbb Z$ with $|e_n|\le N^K$ such that $\sum_{n\in A}e_n\log R_n=0$. Let $0\le u\le qN$, and suppose no level of $A$ lies in $(u,u+qw]$. Then
\[
F(u):=\sum_{n\in A}e_n\sum_{1\le k\le u/n}\frac{(-1)^{k+1}x_n^k}{k}=0.
\]
\end{lemma}

\begin{proof}
Put $D=\lfloor u\rfloor!\,\lcm(1,\dots,H)$. If $kn\le u$ then $k\le qN/(\varepsilon N)\le H$, and
\[
\frac{D}{k(n!)^k}=\frac{\lcm(1,\dots,H)}{k}\cdot\frac{\lfloor u\rfloor!}{(kn)!}\cdot\frac{(kn)!}{(n!)^k}\in\mathbb Z .
\]
Hence $DF(u)\in\mathbb Z$, and $D\le\lcm(1,\dots,H)(qN)^u$.

Since $\sum_k(-1)^{k+1}x_n^k/k=\log R_n$ converges absolutely, $F(u)$ equals minus the sum of the omitted terms. For $n\in A$ the first omitted term has $k_n=\lfloor u/n\rfloor+1$. Then $k_nn>u$, hence $k_nn>u+qw$ by hypothesis. By~\eqref{eq:xn} and $|x_n|\le\frac12$,
\[
\sum_{k\ge k_n}\frac{|x_n|^k}{k}\le2|x_n|^{k_n}\le2e^{-(u+qw)(L-B)} .
\]
Therefore
\[
|DF(u)|\le2\lcm(1,\dots,H)\,N^{K+1}\exp\bigl(u(L+\log q)-(u+qw)(L-B)\bigr).
\]
The exponent equals $-qwL+u\log q+B(u+qw)\le -qN\sqrt L+qN(\log q+2B)$. So $|DF(u)|<1$ for $N$ large, and $F(u)=0$.
\end{proof}

\begin{proposition}\label{prop:rel}
Let $N$ be large and $U$ as in Lemma~\ref{lem:levels}. If $e_n\in\mathbb Z$, $|e_n|\le N^K$ and $\prod_{n\in U}R_n^{e_n}=1$, then $e_n=0$ for all $n\in U$.
\end{proposition}

\begin{proof}
Suppose the support $A=\{n\in U:e_n\neq0\}$ is nonempty. Taking logarithms gives $\sum_{n\in A}e_n\log R_n=0$. Let $a,b$ be as in Lemma~\ref{lem:levels}. By property (2), Lemma~\ref{lem:gap} applies with $u=qa$ and $u=qb$, so $F(qb)-F(qa)=0$.

This difference is the sum of the terms with $qa<kn\le qb$. By property (1) these have $k=q$, i.e.\ $a<n\le b$, and $n\neq b$ by (2). Hence
\[
\sum_{n\in A\cap(a,b)}e_nx_n^q=0 .
\]
Let $r$ be the least element of $A\cap(a,b)$. Applying~\eqref{eq:ratio} to each step $j\to j+1$ with $r\le j<n$ (here $j\ge n_f$, so $f(j)\neq0$), we get $|x_n|\le N^{-1/2}|x_r|$ for $n>r$ in $[\varepsilon N,N]$. Hence
\[
\Bigl|\sum_{n>r}e_nx_n^q\Bigr|\le N^{K+1}N^{-q/2}|x_r|^q<|x_r|^q\le|e_rx_r^q|,
\]
because $q>2K+2$. This is a contradiction.
\end{proof}

\section{Counting valuations and the matching}\label{sec:count}

For $S\subseteq[n_f,N]$ let $\mathcal P_N(S)$ be the set of primes $p>N$ dividing $M_n$ for some $n\in S$.

\begin{lemma}\label{lem:count}
Let $N$ be large and $U$ as in Lemma~\ref{lem:levels}. For $S\subseteq[n_f,N]$ put $s=|S\cap U|$ and $d=|\mathcal P_N(S)|$. If $d\le N$, then
\[
KsL\le(K+1)dL+O(N).
\]
\end{lemma}

\begin{proof}
For $b=(b_n)_{n\in S\cap U}$ with $b_n\in\{0,\dots,N^K\}$, let $Y(b)=\prod_{n\in S\cap U}R_n^{b_n}\in\mathbb Q_{>0}$. Two equal values would give a relation as in Proposition~\ref{prop:rel}. Hence the $Y(b)$ are pairwise distinct, and there are at least $N^{Ks}$ of them. Each $Y(b)$ is determined by its prime valuations $v_p(Y(b))=\sum_nb_n(v_p(M_n)-v_p(n!))$. Note that $\log M_n\le\log(2n!)\le 2NL$.

\emph{Primes $p\le N$.} Here $|v_p(Y)|\le N^K\sum_n(\log M_n+\log n!)/\log2\ll N^{K+2}L$. So each of the $\pi(N)\ll N/L$ coordinates takes $e^{O(L)}$ values, giving $e^{O(N)}$ choices in total.

\emph{Primes $p>N$.} Here $v_p(n!)=0$, $v_p(Y)\ge0$, and $v_p(Y)=0$ unless $p\in\mathcal P_N(S)$. Moreover
\[
\sum_{p>N}v_p(Y)\le\frac1L\sum_{p>N}v_p(Y)\log p\le\frac{N^K}{L}\sum_n\log M_n\le2N^{K+2}=:T .
\]
The number of vectors in $\mathbb Z_{\ge0}^d$ with sum at most $T$ is $\binom{T+d}{d}$. For $1\le d\le N$,
\begin{align*}
\log\binom{T+d}{d}&\le d\log\frac{e(T+d)}{d}\le(K+2)dL-d\log d+O(d)\\
&=(K+1)dL+d\log\frac Nd+O(d)\le(K+1)dL+O(N).
\end{align*}
Comparing $N^{Ks}$ with $e^{O(N)}\binom{T+d}d$ proves the claim. The case $d=0$ is similar.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $I_N=[n_f,N]\cap\mathbb Z$ and $\Delta(N)=\max_{S\subseteq I_N}(|S|-|\mathcal P_N(S)|)$. Fix $S$, and let $s,d$ be as in Lemma~\ref{lem:count}. If $d>N$, then $|S|-d<0$. Otherwise $s\le\frac{K+1}{K}d+O(N/L)$, so
\[
|S|-d\le|S\setminus U|+\frac{s}{K+1}+O\Bigl(\frac NL\Bigr)\le2\varepsilon N+\frac{N}{K+1}+O\Bigl(\frac N{\sqrt L}\Bigr).
\]
Since $\varepsilon$ and $K$ are arbitrary, $\Delta(N)=o(N)$.

Consider the bipartite graph joining $n\in I_N$ to the primes $p\in\mathcal P_N(I_N)$ with $p\mid M_n$. By the deficiency form of Hall's theorem, it has a matching covering all but $\Delta(N)$ vertices of $I_N$. Adding the integers below $n_f$, at most $\Delta(N)+n_f=o(N)$ integers $n\le N$ are unmatched. This proves the first assertion.

For (1), fix $c$ and let $S_c=\{n\in I_N:P(M_n)\le cn\log n\}$. The matched elements of $S_c$ receive distinct primes in $(N,cN\log N]$. Hence $|S_c|\le\pi(cN\log N)+o(N)=(c+o(1))N$. Statement (2) follows from (1), letting $c\to0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:2n}]
The sequence $f(n)=2^n-1$ satisfies (F) with $C_f=3$ and $n_f=1$, since $1\le f(n)\le e^{n}$ and $f(n+1)=2f(n)+1\le3f(n)$.
\end{proof}

\begin{remark}
The hypotheses (F) can be relaxed. Let $g$ be nondecreasing with $g(n)=o(\log n)$ and $\log|f(n)|\le n\,g(n)$. Taking $w=N\sqrt{(g(N)+1)/L}$ in place of $N/\sqrt L$ and $B=g(N)+1+\log(1/\varepsilon)$, the exponent in Lemma~\ref{lem:gap} becomes $-qN\sqrt{(g(N)+1)L}+O(qN(g(N)+1))\to-\infty$, while still $w=o(N)$. Likewise the ratio condition can be weakened to $|f(n+1)|\le n^{1-\theta}|f(n)|$ for a fixed $\theta>0$, by taking $q>2(K+1)/\theta$ in addition to the conditions of Section~\ref{sec:phase}. The ratio condition is what isolates a single dominant term in Proposition~\ref{prop:rel}.
\end{remark}

\section{Proof of Theorem~\ref{thm:least}}

Throughout this section $Q$ denotes a prime. It is unrelated to the auxiliary prime $q$ of Sections~\ref{sec:phase}--\ref{sec:count}.

\begin{lemma}[Wilson reflection]\label{lem:wilson}
Let $Q$ be an odd prime, $0\le n\le Q-1$, and $m=Q-1-n$. Then $m\equiv n\pmod 2$ and $n!\,m!\equiv(-1)^{n+1}\pmod Q$. Consequently, if $Q\mid n!+1$, then
\[
Q\mid m!+1\ \text{ if $n$ is odd},\qquad Q\mid m!-1\ \text{ if $n$ is even}.
\]
\end{lemma}

\begin{proof}
We have $(Q-1)!=n!\prod_{i=1}^{m}(Q-i)\equiv(-1)^{m}n!\,m!\pmod Q$, and $(Q-1)!\equiv-1$ by Wilson's theorem. Since $Q-1$ is even, $m\equiv n\pmod2$, so $n!\,m!\equiv(-1)^{m+1}=(-1)^{n+1}$. If moreover $n!\equiv-1$, this gives $m!\equiv(-1)^{n}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:least}]
Let $C>2$, fix $c<1/2$ with $1/c<C$, and fix a parity $\sigma\in\{0,1\}$. Apply Theorem~\ref{thm:main}(1) with $f=1$. For large $N$ the number of $n\le N$ with $P(n!+1)>cn\log n$ is at least $(1-c-o(1))N$. At most $\lceil N/2\rceil$ integers $n\le N$ have parity $1-\sigma$, so at least $(\frac12-c-o(1))N$ of these $n$ satisfy $n\equiv\sigma\pmod 2$. Hence there are infinitely many $n\ge3$ with $n\equiv\sigma\pmod2$ and a prime $Q\mid n!+1$ with $Q>cn\log n$. Such a $Q$ is odd, because $n!+1$ is odd, and $Q>n$ since $Q\nmid n!$.

For such $n$ let $m=Q-1-n$, and let $\epsilon=1$ if $\sigma=1$, $\epsilon=-1$ if $\sigma=0$. By Lemma~\ref{lem:wilson}, $m\equiv\sigma\pmod 2$ and $Q\mid m!+\epsilon$. Every prime factor of $m!+\epsilon$ exceeds $m$. Hence
\[
m<p(m!+\epsilon)\le Q=m+n+1 .
\]
Also $m>cn\log n-n-1\to\infty$, so infinitely many distinct $m$ arise. We bound $n+1$ in terms of $m$:
\begin{itemize}
\item If $n\le m/(\log m)^2$, then $n+1\le 2m/(\log m)^2<(C-1/c)\,m/\log m$ for large $m$.
\item Otherwise $\log n\ge\log m-2\log\log m$. From $m+n+1=Q>cn\log n$ we get
\[
n<\frac{m+1}{c\log n-1}\le\Bigl(\frac1c+o(1)\Bigr)\frac{m}{\log m}.
\]
\end{itemize}
In both cases $n+1<Cm/\log m$ for $m$ large. Taking $\sigma=1$ gives the statement for $m!+1$, and $\sigma=0$ gives it for $m!-1$.
\end{proof}

\begin{remark}
For comparison, Erd\H os and Stewart~\cite{ES76} proved $p(m!+1)-m\ge(1-o(1))\log m\log\log m$ when $m+1$ is composite, while Theorem~\ref{thm:least} gives $p(m!+1)-m<Cm/\log m$ for infinitely many odd $m$. More generally, each odd $n$ with a prime $Q\mid n!+1$, $Q>n\,h$, $h>1$, yields an odd $m$ with $p(m!+1)-m\le(m+1)/(h-1)+1$. The restriction $C>2$ comes from applying the pigeonhole bound to one parity class only.
\end{remark}

\begin{remark}
Two numerical examples. The number $11!+1=39916801$ is prime, so $p(m!+1)\le m+12$ for $m=39916789$. Also $9!+1=19\cdot71\cdot269$, so $p(259!+1)=269$.
\end{remark}

\section{Powers of factorials}\label{sec:powers}

The method applies equally to $M_n=(n!)^\nu+f(n)$.

\begin{theorem}\label{thm:power}
Let $\nu\ge1$ be an integer, let $f$ satisfy \textup{(F)}, and put $M_n=(n!)^\nu+f(n)$. Then all but $o(N)$ of the integers $n\le N$ can be assigned pairwise distinct primes $p_n>N$ with $p_n\mid M_n$. In particular, for $0<c<1$ the set of $n$ with $P(M_n)>cn\log n$ has lower density at least $1-c$.
\end{theorem}

\begin{proof}
We indicate the changes to Sections~\ref{sec:phase}--\ref{sec:count}. Put $x_n=f(n)/(n!)^\nu$ and $R_n=1+x_n$.
\begin{itemize}
\item In Lemma~\ref{lem:gap}, the term $x_n^k/k$ has denominator dividing $k(n!)^{\nu k}$, and $(n!)^{\nu k}\mid(\nu kn)!$. Replace the condition $kn\le u$ by $\nu kn\le u$, and the hypothesis by: no number $\nu kn$ with $n\in A$ lies in $(u,u+\nu qw]$. Then $D=\lfloor u\rfloor!\,\lcm(1,\dots,H)$ works as before, since $\nu kn\le u\le \nu qN$ forces $k\le H$.
\item Now $\log|x_n|\le-\nu n(L-B)$, and the tail of each truncated series is at most $2e^{-(u+\nu qw)(L-B)}$. With $D\le\lcm(1,\dots,H)(\nu qN)^u$, the exponent becomes $-\nu qwL+u\log(\nu q)+B(u+\nu qw)$, which is $\le-\nu qN\sqrt L+O(N)$ for $0\le u\le \nu qN$.
\item In Proposition~\ref{prop:rel}, take $u=\nu qa$ and $u=\nu qb$. The hypothesis of the modified Lemma~\ref{lem:gap} is exactly property (2) of Lemma~\ref{lem:levels}, scaled by $\nu$. The surviving terms are again $\sum_{n\in A\cap(a,b)}e_nx_n^q$. The ratio bound becomes $|x_{n+1}/x_n|\le C_f/(n+1)^\nu<N^{-1/2}$.
\item In Lemma~\ref{lem:count}, $\log M_n\le 2\nu NL$, so $T$ is multiplied by $\nu$, and $v_p(Y)=\sum_nb_n(v_p(M_n)-\nu v_p(n!))$; this changes only the $O(N)$ terms. All constants now depend also on $\nu$, and $n_f$ is enlarged so that $|x_n|\le\frac12$.
\end{itemize}
Everything else is unchanged.
\end{proof}

For $m\ge2$, every prime factor of $(m!)^2+1$ exceeds $m$ and is $\equiv1\pmod 4$. For this sequence the parity restriction of Theorem~\ref{thm:least} disappears.

\begin{corollary}\label{cor:square}
For every $C>1$ there are infinitely many $m$ with
\[
m<p\bigl((m!)^2+1\bigr)<m\Bigl(1+\frac{C}{\log m}\Bigr).
\]
\end{corollary}

\begin{proof}
Let $Q$ be a prime dividing $(n!)^2+1$, with $n\ge2$, and let $m=Q-1-n$. Then $Q$ is odd, and $Q>n$ since $Q\nmid n!$. By Lemma~\ref{lem:wilson}, $(n!\,m!)^2\equiv1\pmod Q$, so $(m!)^2\equiv(n!)^{-2}\equiv-1$, i.e.\ $Q\mid(m!)^2+1$. Fix $c<1$ with $1/c<C$. By Theorem~\ref{thm:power} with $\nu=2$ and $f=1$, there are infinitely many $n$ with such a prime $Q>cn\log n$. The rest of the proof of Theorem~\ref{thm:least} applies verbatim, now without any parity restriction.
\end{proof}

\begin{remark}
Numerically, $101\mid(7!)^2+1$, hence $p\bigl((93!)^2+1\bigr)=101$, since $97\nmid(93!)^2+1$. Likewise $251501\mid(7!)^2+1$ gives $p\bigl((251493!)^2+1\bigr)\le251501$. These were checked by direct computation.
\end{remark}

\section{An effective version}\label{sec:effective}

The only step above with no explicit dependence on $\varepsilon$ is the use of Kronecker's theorem in Lemma~\ref{lem:phase}. Here $C_f$ and $n_f$ are regarded as given data of $f$, and the choice of $\beta$ in Lemma~\ref{lem:levels} is a pigeonhole argument with no size condition. Replacing it by a quantitative form gives an explicit rate.

\begin{lemma}[quantitative Kronecker]\label{lem:qk}
Let $\omega_1,\dots,\omega_r$ and $\theta_1,\dots,\theta_r$ be real numbers, $0<\eta<\frac14$, and let $M\ge r/\eta^2$ be an integer. Suppose $|k_1\omega_1+\dots+k_r\omega_r|\ge\delta_0>0$ for every nonzero $k\in\mathbb Z^r$ with $\max|k_i|\le M$. If $T\ge(2M+1)^r/\delta_0$, then there is $\tau\in[T,2T]$ with $\|\tau\omega_i-\theta_i\|<\eta$ for $i=1,\dots,r$.
\end{lemma}

\begin{proof}
Write $e(x)=e^{2\pi ix}$, and let $F(x)=\sum_{|j|\le M}\bigl(1-\frac{|j|}{M+1}\bigr)e(jx)$ be the Fej\'er kernel. Then $F(x)=\frac1{M+1}\bigl|\sum_{j=0}^Me(jx)\bigr|^2\ge0$, and since $\sin(\pi y)\ge2y$ for $0\le y\le\frac12$,
\[
F(x)\le\frac{1}{(M+1)\sin^2(\pi\|x\|)}\le\frac1{4(M+1)\|x\|^2}.
\]
Put $x_i(\tau)=\tau\omega_i-\theta_i$. For $S\subseteq\{1,\dots,r\}$ let
\[
I_S=\frac1T\int_T^{2T}\prod_{i\in S}F(x_i(\tau))\,d\tau .
\]
Expanding the product, $I_S$ is a sum over $k\in\mathbb Z^r$ supported on $S$ with $|k_i|\le M$ of terms of modulus at most $\bigl|\frac1T\int_T^{2T}e(\tau\,k\cdot\omega)\,d\tau\bigr|$. The term $k=0$ equals $1$. Each other term has modulus at most $1/(\pi T|k\cdot\omega|)\le1/(\pi T\delta_0)$. Hence $|I_S-1|\le(2M+1)^r/(\pi T\delta_0)\le\frac1\pi$.

Let $G$ be the set of $\tau\in[T,2T]$ with $\|x_i(\tau)\|<\eta$ for all $i$. If $\tau\notin G$, some $i$ has $\|x_i(\tau)\|\ge\eta$, and then
\[
\prod_{j}F(x_j)\le\frac1{4(M+1)\eta^2}\prod_{j\neq i}F(x_j).
\]
Summing over $i$ and integrating gives
\[
\frac1T\int_{[T,2T]\setminus G}\prod_jF(x_j)\le\frac{r(1+1/\pi)}{4(M+1)\eta^2}<\frac13 .
\]
Since $I_{\{1,\dots,r\}}\ge1-\frac1\pi>\frac13$, the set $G$ has positive measure.
\end{proof}

\begin{lemma}\label{lem:delta0}
Let $H\ge2$, let $\ell_1,\dots,\ell_r$ be the primes up to $H$, and let $k\in\mathbb Z^r\setminus\{0\}$ with $\max|k_i|\le M$. Then $|\sum k_i\log\ell_i|\ge H^{-Mr}$.
\end{lemma}

\begin{proof}
The sum equals $\log(A/B)$ with $A=\prod\ell_i^{\max(k_i,0)}$ and $B=\prod\ell_i^{\max(-k_i,0)}$. These are distinct by unique factorisation, and both are at most $H^{Mr}$. For $x>0$ we have $|\log x|\ge|x-1|/\max(1,x)$. Hence $|\log(A/B)|\ge|A-B|/\max(A,B)\ge H^{-Mr}$.
\end{proof}

\begin{theorem}\label{thm:effective}
Let $f$ satisfy \textup{(F)}. Then the number of $n\le N$ that are not matched in Theorem~\ref{thm:main} is $O_f\bigl(N(\log\log N)^{-1/9}\bigr)$. Consequently, for all $n\le N$ outside a set of size $O_f\bigl(N(\log\log N)^{-1/9}\bigr)$,
\[
P(n!+f(n))>\frac{n\log n}{(\log\log n)^{1/9}}\qquad(n\ge16).
\]
\end{theorem}

\begin{proof}
Let $0<\varepsilon\le\varepsilon_0$, where $\varepsilon_0>0$ is a suitable absolute constant (each ``for small $\varepsilon$'' below refers to it), take $K=\lceil1/\varepsilon\rceil$, and let $q,H$ be as in Section~\ref{sec:phase}. By Bertrand's postulate $q\le20/\varepsilon$, so $H\le61\varepsilon^{-2}$. Let $r=\pi(H)$, and let $\delta$ and $\theta_\ell$ be as in the proof of Lemma~\ref{lem:phase}. Choose $\eta$ with $\eta(1+2\log_2H)=\frac14\delta\log2$; then $\eta\ge\varepsilon^2$ for small $\varepsilon$. Put $M=\lceil r/\eta^2\rceil\le62\varepsilon^{-6}$.

By Lemma~\ref{lem:delta0} we may take $\delta_0=H^{-Mr}$ in Lemma~\ref{lem:qk}. Then $\log\bigl((2M+1)^r/\delta_0\bigr)\le r\log(3M)+Mr\log H\le\varepsilon^{-9}$ for small $\varepsilon$. So Lemma~\ref{lem:phase} holds with some $\tau\le2e^{\varepsilon^{-9}}$, and the same $\lambda=\frac14\delta\log2\ge\varepsilon^2$.

In Lemma~\ref{lem:levels} we have $c_0\ge\varepsilon^4/(8\tau)$ for small $\varepsilon$, and we take $J=\lceil3q/c_0\rceil+1\le e^{2\varepsilon^{-9}}$. The proof of Lemma~\ref{lem:levels} needs $qw<\frac23c_0N$. The deletions near $G$ number at most $3(J+1)N/\sqrt L$, and we need this to be at most $\varepsilon N$. Both hold once $\sqrt L\ge e^{3\varepsilon^{-9}}$, i.e.\ once $\log\log N\ge6\varepsilon^{-9}$.

The other places where $N$ is required to be large only need $\sqrt L$ to exceed a fixed polynomial in $1/\varepsilon$, with constants depending on $f$. These are Lemma~\ref{lem:gap}, where we need $\sqrt L>2(\log q+2B)+o(1)$; inequality~\eqref{eq:ratio}; and Lemma~\ref{lem:count}. In Lemma~\ref{lem:count} the primes $p\le N$ contribute $O(KN)$, while the $O(d)$ in the binomial estimate is absolute; so the error term in $s-d\le s/(K+1)+O(N/L)$ is still $O(N/L)$. Hence, for $\varepsilon=(6/\log\log N)^{1/9}$ and $N\ge N_0(f)$,
\[
\Delta(N)\le2\varepsilon N+\frac{3(J+1)N}{\sqrt L}+\frac{N}{K+1}+O_f\Bigl(\frac{N}{L}\Bigr)+n_f\le4\varepsilon N ,
\]
since $\sqrt L=e^{3\varepsilon^{-9}}$ and $J+1\le L^{1/3}+1$ make the second term at most $4NL^{-1/6}=o(\varepsilon N)$, and $N/(K+1)\le\varepsilon N$. This is the first assertion.

For the second, let $g=(\log\log N)^{-1/9}$. The integers $n\in(N/\log N,N]$ that are matched and have $P(M_n)\le N\log N\cdot g$ receive distinct primes up to $N g\log N$, so there are at most $\pi(gN\log N)\ll gN$ of them. For $n\in(N/\log N,N]$ we have $n\log n\,(\log\log n)^{-1/9}\le N g\log N\,(1+o(1))$. Adding the unmatched integers and the integers $n\le N/\log N$ proves the claim; the factor $1+o(1)$ is absorbed by applying the count with $2g$ in place of $g$.
\end{proof}

\begin{remark}
The exponent $1/9$ is not optimised. The rate comes from the double-exponential dependence of $N$ on $\varepsilon$: $\log\tau$ is polynomial in $1/\varepsilon$, while $\log N$ must exceed roughly $\tau^2$.
\end{remark}

\section*{Acknowledgements}
The proof of Theorem~\ref{thm:main} follows convariance~\cite{Conv}. Our contributions are the extensions to non-polynomial $f$ and to powers of factorials, the effective rate, Theorem~\ref{thm:least} and Corollary~\ref{cor:square}. This work was carried out with substantial assistance from AI language models (Claude, by Anthropic). They were used to search the literature, to check the argument of~\cite{Conv}, to find the extension and the application to least prime factors, and to prepare the manuscript. The author takes full responsibility for the content.

\end{document}